\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=12cm,textheight=18.5cm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On the Eventual Periodicity of Last Nonzero Digits of n to the n},pdfauthor={Chea Luke Berg}}
\usepackage{setspace}
\allowdisplaybreaks[2]
\setlist[enumerate]{leftmargin=*,itemsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\remd}[2]{\operatorname{rem}_{#1}(#2)}

\title{On the Eventual Periodicity of Last Nonzero Digits of $n^n$}
\author{Chea Luke Berg\\\small Independent Researcher}
\date{November 12, 2026}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
For every integer base $b\ge 2$, consider the sequence of last nonzero base-$b$ digits of $n^n$. An explicit valuation construction excludes every eventual period when $b$ contains at least two distinct prime divisors. Separate congruence arguments exclude odd prime-power bases and bases $2^a$ with $a$ not a power of two. For $b=2^{2^s}$, direct congruences give a period equal to $b$. Together these cases yield the classification formulated as Conjecture~11 by Grau and Oller-Marc\'en. All cases are derived within the paper; the proof is organized into explicit divisibility identities, constructive residue choices, and case-by-case reconstruction.
\end{abstract}

\section{Exact statement and logical form}
The terminology and target are those of Grau and Oller-Marc\'en~\cite{GrauOller}, who studied last nonzero digits of $n^n$ in an arbitrary integer base. The question is not whether $n^n$ itself repeats modulo $b$. When $b\mid n^n$, the factors producing the trailing zero digits are first deleted; the resulting integer, rather than $n^n$, is reduced modulo $b$. In a composite base the deletion may leave some, but not all, powers of its prime factors.

\begin{definition}[Trailing-zero exponent]\label{def:nu}
For integers $b\ge2$ and $x\ge1$ put
\begin{equation}\label{eq:nu}
\nu_b(x)=\max\{j\in\Z_{\ge0}: b^j\mid x\}.
\end{equation}
This maximum exists: the integer $j=0$ is admissible, whereas $b^j>x$ is impossible for all sufficiently large $j$. Set
\begin{equation}\label{eq:U}
 U_b(x)=\frac{x}{b^{\nu_b(x)}}.
\end{equation}
Thus $U_b(x)\in\N$ and $b\nmid U_b(x)$.
\end{definition}
\begin{definition}[Last nonzero digit]\label{def:digit}
The digit $L_b(x)$ is the unique integer in $\{1,2,\ldots,b-1\}$ such that
\begin{equation}\label{eq:last}
 L_b(x)\equiv U_b(x)\pmod b.
\end{equation}
Define the sequence
\begin{equation}\label{eq:seq}
 \mathfrak S_b(n)=L_b(n^n),\qquad n\in\N.
\end{equation}
\end{definition}
The residue in Definition~\ref{def:digit} cannot be zero: if $U_b(x)\equiv0\pmod b$, then $b\mid U_b(x)$, contrary to the maximality of $\nu_b(x)$. Therefore there is exactly one digit in $\{1,\ldots,b-1\}$ satisfying~\eqref{eq:last}.

\begin{definition}[Eventual period]\label{def:period}
A positive integer $T$ is an eventual period of a sequence $(a_n)_{n\ge1}$ if there is an integer $N\ge1$ such that
\begin{equation}\label{eq:perioddef}
 a_{n+T}=a_n\qquad\text{for every integer }n\ge N.
\end{equation}
Periodicity from the first term means~\eqref{eq:perioddef} with $N=1$.
\end{definition}

\begin{theorem}[Classification]\label{thm:main}
For every integer $b\ge2$, the sequence $\bigl(\mathfrak S_b(n)\bigr)_{n\ge1}$ is eventually periodic if and only if
\begin{equation}\label{eq:target}
 b=2^{2^s}\quad\text{for some integer }s\ge0.
\end{equation}
For each base in~\eqref{eq:target}, the equality
\begin{equation}\label{eq:positive-target}
 \mathfrak S_b(n+b)=\mathfrak S_b(n)\qquad(n\ge1)
\end{equation}
holds.
\end{theorem}

The negative statement in Theorem~\ref{thm:main} requires the logical negation of eventual periodicity, namely
\begin{equation}\label{eq:logicaltarget}
\boxed{\forall T\in\N\;\forall N\in\N\;\exists n\in\N:\quad
 n\ge N\ \text{and}\ \mathfrak S_b(n+T)\ne\mathfrak S_b(n).}
\end{equation}
One fixed counterexample $n$ is insufficient: the index $n$ must be chosen beyond every proposed threshold $N$, and the construction must work for every proposed $T$. The following arguments keep $T$ and $N$ arbitrary until a contradiction is obtained.

Every $b\ge2$ has exactly one of three forms:
\begin{equation}\label{eq:partition}
\begin{cases}
\text{(I) }b\text{ has at least two distinct prime factors};\\
\text{(II) }b=p^a\text{ with }p\text{ an odd prime and }a\ge1;\\
\text{(III) }b=2^a\text{ with }a\ge1.
\end{cases}
\end{equation}
Case (III) is subsequently divided according to whether $a$ is a power of two. The four resulting classes are pairwise disjoint and exhaust all possible bases. The four proofs are independent of numerical testing.

\section{Arithmetic identities underlying the digits}
\begin{definition}[Prime-adic valuation]\label{def:val}
For a prime $p$ and an integer $x\ge1$, the integer $v_p(x)$ is determined uniquely by
\begin{equation}\label{eq:val-def}
 x=p^{v_p(x)}u,\qquad u\in\N,\quad p\nmid u.
\end{equation}
In particular $v_p(1)=0$ and $v_p(p)=1$.
\end{definition}

\begin{lemma}[Valuations of products and powers]\label{lem:vp}
For all positive integers $x,y,e$,
\begin{align}
 v_p(xy)&=v_p(x)+v_p(y),\label{eq:prod-v}\\
 v_p(x^e)&=e\,v_p(x).\label{eq:power-v}
\end{align}
\end{lemma}
\begin{proof}
By Definition~\ref{def:val}, write $x=p^r u$ and $y=p^s v$, where $p\nmid u$ and $p\nmid v$. Then
\begin{align*}
xy&=(p^r u)(p^s v) &&\text{by substitution},\\
  &=p^{r+s}(uv) &&\text{by the exponent law}.
\end{align*}
As $p$ is prime and neither $u$ nor $v$ is divisible by $p$, Euclid's lemma gives $p\nmid uv$. Hence the exponent of $p$ in $xy$ is exactly $r+s$, proving~\eqref{eq:prod-v}. Repeating the product identity $e$ times gives
\[
 v_p(x^e)=\underbrace{v_p(x)+\cdots+v_p(x)}_{e\text{ summands}}=e\,v_p(x),
\]
which proves~\eqref{eq:power-v}.
\end{proof}

\begin{lemma}[Trailing-zero formula for arbitrary bases]\label{lem:zero}
Suppose
\begin{equation}\label{eq:b-factor}
 b=\prod_{i=1}^{r}p_i^{a_i},\qquad r\ge1,\quad a_i\ge1,
\end{equation}
where $p_1,\ldots,p_r$ are pairwise distinct primes. For every $x\ge1$,
\begin{equation}\label{eq:zero-formula}
 \nu_b(x)=\min_{1\le i\le r}\left\lfloor\frac{v_{p_i}(x)}{a_i}\right\rfloor.
\end{equation}
For every $n\ge1$,
\begin{equation}\label{eq:power-zero}
 \nu_b(n^n)=\min_{1\le i\le r}\left\lfloor\frac{n\,v_{p_i}(n)}{a_i}\right\rfloor.
\end{equation}
\end{lemma}
\begin{proof}
Let $j\ge0$ be an integer. Starting with the definition of divisibility,
\begin{align*}
 b^j\mid x
 &\iff\left(\prod_{i=1}^r p_i^{a_i}\right)^j\mid x
      &&\text{by~\eqref{eq:b-factor}}\\
 &\iff\prod_{i=1}^r p_i^{ja_i}\mid x
      &&\text{by the power rule}\\
 &\iff ja_i\le v_{p_i}(x)\quad(1\le i\le r)
      &&\text{by unique factorization}\\
 &\iff j\le\frac{v_{p_i}(x)}{a_i}\quad(1\le i\le r)
      &&\text{since each }a_i>0\\
 &\iff j\le\left\lfloor\frac{v_{p_i}(x)}{a_i}\right\rfloor
        \quad(1\le i\le r)
      &&\text{since }j\in\Z.
\end{align*}
Thus the admissible exponents are exactly the integers $j$ satisfying
\[
 0\le j\le \min_i\left\lfloor\frac{v_{p_i}(x)}{a_i}\right\rfloor.
\]
The largest such exponent is precisely the right-hand side of~\eqref{eq:zero-formula}; by Definition~\ref{def:nu} the left-hand side is $\nu_b(x)$. To obtain~\eqref{eq:power-zero}, substitute $x=n^n$ and use~\eqref{eq:power-v} separately for every prime $p_i$:
\[
 v_{p_i}(n^n)=n\,v_{p_i}(n).
\]
\end{proof}

\begin{lemma}[Reduction preserves divisibility by a prime factor]\label{lem:modp}
Let $p$ be any prime divisor of $b$. For $x\ge1$,
\begin{equation}\label{eq:modp}
 p\mid L_b(x)\iff p\mid U_b(x)\iff v_p(U_b(x))\ge1.
\end{equation}
\end{lemma}
\begin{proof}
By~\eqref{eq:last}, some integer $h$ satisfies $L_b(x)-U_b(x)=hb$. Because $p\mid b$, this identity yields
\[
 L_b(x)-U_b(x)=p\left(h\frac{b}{p}\right),
\]
so $L_b(x)\equiv U_b(x)\pmod p$. Thus either both integers are divisible by $p$, or neither is. The last equivalence is the definition of $v_p(U_b(x))$.
\end{proof}

\begin{lemma}[Valuation after a large divisibility shift]\label{lem:sum}
Let $p$ be prime and let $u,T\ge1$. If
\begin{equation}\label{eq:strict}
 v_p(u)>v_p(T),
\end{equation}
then
\begin{equation}\label{eq:shift-val}
 v_p(u+T)=v_p(T).
\end{equation}
\end{lemma}
\begin{proof}
Set $c=v_p(T)$. There are integers $t\ge1$ and $z\ge1$ with
\begin{equation}\label{eq:split-sum}
 T=p^ct,\quad p\nmid t,\qquad u=p^{c+1}z,
\end{equation}
where the last factorization is permitted by the strict inequality~\eqref{eq:strict}. Hence
\begin{align*}
 u+T&=p^{c+1}z+p^ct &&\text{by~\eqref{eq:split-sum}}\\
 &=p^c(pz+t) &&\text{by factoring }p^c.
\end{align*}
Modulo $p$ one has $pz+t\equiv t\not\equiv0\pmod p$. Therefore $p\nmid(pz+t)$ and the valuation of $u+T$ is exactly $c$.
\end{proof}

\begin{lemma}[Floor and finite minimum]\label{lem:floor}
For a finite nonempty family of real numbers $x_i$ and every real $y>0$,
\begin{equation}\label{eq:floor-min}
 \min_i\lfloor yx_i\rfloor=\left\lfloor y\min_i x_i\right\rfloor.
\end{equation}
\end{lemma}
\begin{proof}
Choose an index $j$ with $x_j=\min_i x_i$; it exists because the family is finite. Since $y>0$, $yx_j\le yx_i$ for every $i$. The floor function is nondecreasing, so $\lfloor yx_j\rfloor\le\lfloor yx_i\rfloor$ for every $i$. Consequently the left-hand side is $\lfloor yx_j\rfloor$, which is the right-hand side.
\end{proof}

\begin{definition}[Least nonnegative remainder]\label{def:rem}
For positive $a$ and any integer $z\ge0$ set
\begin{equation}\label{eq:rem}
 \remd{a}{z}=z-a\left\lfloor\frac za\right\rfloor.
\end{equation}
Because $\lfloor z/a\rfloor\le z/a<\lfloor z/a\rfloor+1$, multiplication by $a>0$ gives
\[
 a\left\lfloor\frac za\right\rfloor\le z
 <a\left\lfloor\frac za\right\rfloor+a.
\]
Subtracting $a\lfloor z/a\rfloor$ yields
\begin{equation}\label{eq:rem-range}
 0\le\remd{a}{z}<a.
\end{equation}
Moreover $z-\remd{a}{z}$ is a multiple of $a$, so $\remd{a}{z}$ is the unique integer in $\{0,\ldots,a-1\}$ congruent to $z$ modulo $a$.
\end{definition}

\begin{lemma}[Exact difference modulus]\label{lem:d}
Let $a\ge1$ and $c\ge0$, and set
\begin{equation}\label{eq:gd}
 g=\gcd(a,c),\qquad d=\frac ag.
\end{equation}
For any integers $x,y$,
\begin{equation}\label{eq:diff-equiv}
 d\mid(y-x)\iff a\mid c(y-x).
\end{equation}
If $cx$ and $cy$ are nonnegative, these equivalent conditions imply
\begin{equation}\label{eq:same-rem}
 \remd{a}{cx}=\remd{a}{cy}.
\end{equation}
\end{lemma}
\begin{proof}
By~\eqref{eq:gd}, write $a=gd$ and $c=gc'$ for some $c'\ge0$. The equality $\gcd(d,c')=1$ holds: a positive integer dividing both $d$ and $c'$ would, after multiplication by $g$, produce a common divisor of $a$ and $c$ larger than $g$. Thus
\begin{align*}
 a\mid c(y-x)
 &\iff gd\mid gc'(y-x) &&\text{by substitution}\\
 &\iff d\mid c'(y-x) &&\text{by cancellation of }g\\
 &\iff d\mid(y-x) &&\text{since }\gcd(d,c')=1.
\end{align*}
The last equivalence is Euclid's lemma (and is also valid when $c'=0$, since then $d=1$). If $a\mid c(y-x)$, then $cx\equiv cy\pmod a$. By the uniqueness established in Definition~\ref{def:rem}, their least nonnegative remainders are equal.
\end{proof}

\section{The selected prime and the shifted residual state}
Let $b$ have the factorization~\eqref{eq:b-factor}, and let $T\ge1$ be arbitrary. For each $i$ define the rational number
\begin{equation}\label{eq:ratios}
 \rho_i=\frac{v_{p_i}(T)}{a_i}.
\end{equation}
The finite nonempty set $\{\rho_1,\ldots,\rho_r\}$ possesses a minimum. Fix an index $j$ attaining it and use the notation
\begin{equation}\label{eq:pchoice}
\begin{aligned}
 p&=p_j,\quad a=a_j=v_p(b),\quad c=v_p(T),\\
 \rho&=\frac ca=\min_i\rho_i,\quad d=\frac{a}{\gcd(a,c)}.
\end{aligned}
\end{equation}
No hypothesis on $c$ is introduced: it may equal zero. If several ratios are minimal, fix any one of them. The following computations use only the minimizing property, not uniqueness.

\begin{proposition}[Shifted residual valuation]\label{prop:state}
Let $u\ge1$ satisfy
\begin{equation}\label{eq:u-condition}
 v_{p_i}(u)>v_{p_i}(T)\qquad(1\le i\le r),
\end{equation}
and put $y=u+T$. Then
\begin{equation}\label{eq:shifted-zero}
 \nu_b(y^y)=\left\lfloor\frac{cy}{a}\right\rfloor
\end{equation}
and
\begin{equation}\label{eq:shifted-rem}
 v_p\bigl(U_b(y^y)\bigr)=cy-a\left\lfloor\frac{cy}{a}\right\rfloor
 =\remd{a}{cy}.
\end{equation}
Consequently,
\begin{equation}\label{eq:shift-p-indicator}
 p\mid\mathfrak S_b(y)\iff\remd{a}{cy}\ge1.
\end{equation}
\end{proposition}
\begin{proof}
By~\eqref{eq:u-condition}, Lemma~\ref{lem:sum} applies at each prime $p_i$ and gives
\begin{equation}\label{eq:each-v}
 v_{p_i}(y)=v_{p_i}(u+T)=v_{p_i}(T),\qquad1\le i\le r.
\end{equation}
The trailing-zero exponent is then calculated by substituting one equality at a time:
\begin{align}
 \nu_b(y^y)
 &=\min_i\left\lfloor\frac{v_{p_i}(y^y)}{a_i}\right\rfloor
 &&\text{by~\eqref{eq:zero-formula}}\notag\\
 &=\min_i\left\lfloor\frac{y\,v_{p_i}(y)}{a_i}\right\rfloor
 &&\text{by~\eqref{eq:power-v}}\notag\\
 &=\min_i\left\lfloor\frac{y\,v_{p_i}(T)}{a_i}\right\rfloor
 &&\text{by~\eqref{eq:each-v}}\notag\\
 &=\left\lfloor y\min_i\frac{v_{p_i}(T)}{a_i}\right\rfloor
 &&\text{by Lemma~\ref{lem:floor}}\notag\\
 &=\left\lfloor\frac{cy}{a}\right\rfloor
 &&\text{by~\eqref{eq:pchoice}}.\label{eq:all-floor-lines}
\end{align}
This proves~\eqref{eq:shifted-zero}. To compute what remains after dividing by $b^{\nu_b(y^y)}$, start from the exact integer identity
\[
 U_b(y^y)=\frac{y^y}{b^{\nu_b(y^y)}}.
\]
The denominator divides the numerator by definition. Taking the valuation at $p$ and applying Lemma~\ref{lem:vp} yields
\begin{align}
 v_p\bigl(U_b(y^y)\bigr)
 &=v_p(y^y)-v_p\bigl(b^{\nu_b(y^y)}\bigr)
 &&\text{because }y^y=b^{\nu_b(y^y)}U_b(y^y)\notag\\
 &=y\,v_p(y)-\nu_b(y^y)\,v_p(b)
 &&\text{by~\eqref{eq:power-v}}\notag\\
 &=yc-a\nu_b(y^y)
 &&\text{since }v_p(y)=c,\ v_p(b)=a\notag\\
 &=yc-a\left\lfloor\frac{cy}{a}\right\rfloor
 &&\text{by~\eqref{eq:shifted-zero}}\notag\\
 &=\remd{a}{cy} &&\text{by~\eqref{eq:rem}}.\label{eq:expanded-rem}
\end{align}
Lemma~\ref{lem:modp} says that $p$ divides the last nonzero digit precisely when this valuation is positive. Since~\eqref{eq:rem-range} makes the valuation a nonnegative integer, positivity is equivalent to being at least $1$, proving~\eqref{eq:shift-p-indicator}.
\end{proof}

\begin{proposition}[Two shifted inputs have the same selected-prime status]\label{prop:pair}
Let $u_0,u_1\ge1$ both satisfy~\eqref{eq:u-condition} and assume
\begin{equation}\label{eq:pairdiff}
 d\mid(u_1-u_0).
\end{equation}
Put $y_0=u_0+T$ and $y_1=u_1+T$. Then
\begin{equation}\label{eq:paired-valuations}
 v_p\bigl(U_b(y_0^{y_0})\bigr)
 =v_p\bigl(U_b(y_1^{y_1})\bigr)
\end{equation}
and hence
\begin{equation}\label{eq:paired-p}
 p\mid\mathfrak S_b(u_0+T)\iff p\mid\mathfrak S_b(u_1+T).
\end{equation}
\end{proposition}
\begin{proof}
Subtract the shifted indices exactly:
\begin{align*}
 y_1-y_0
 &=(u_1+T)-(u_0+T) &&\text{by the definitions of }y_0,y_1\\
 &=u_1-u_0 &&\text{because the two }T\text{-terms cancel}.
\end{align*}
Therefore~\eqref{eq:pairdiff} implies $d\mid(y_1-y_0)$. Lemma~\ref{lem:d} gives
\[
 \remd{a}{cy_1}=\remd{a}{cy_0}.
\]
Apply~\eqref{eq:shifted-rem} to $u_1$ and $u_0$ separately. Their left-hand sides are the valuations in~\eqref{eq:paired-valuations}, proving equality. Finally use Lemma~\ref{lem:modp} at both indices to obtain~\eqref{eq:paired-p}.
\end{proof}

The conclusion~\eqref{eq:paired-p} concerns the divisibility of the two digits by $p$, not the equality of the two complete digits. Such a single-prime indicator is sufficient for the mixed-prime contradiction below. In the odd-prime-power case, a stronger congruence will be established instead.

\section{Case I: at least two distinct prime divisors}
Throughout this section $b$ has the factorization~\eqref{eq:b-factor} with $r\ge2$. The numbers $T,N\ge1$ are entirely arbitrary. Retain the selected prime and integers $p,a,c,d$ from~\eqref{eq:pchoice}. Select a second prime
\begin{equation}\label{eq:qchoice}
 q\mid b,\qquad q\ne p.
\end{equation}
Such a $q$ exists because $r\ge2$. Its purpose is to ensure that all powers of $b$ are deleted from the unshifted expression at one endpoint, while a factor $p$ survives.

\begin{lemma}[Splitting the difference modulus]\label{lem:splitd}
There are unique positive coprime integers $d_{\mathrm{in}}$ and $d_{\mathrm{out}}$ satisfying
\begin{equation}\label{eq:dsplit}
 d=d_{\mathrm{in}}d_{\mathrm{out}},\qquad
 \gcd(d_{\mathrm{out}},b)=1,
\end{equation}
where every prime dividing $d_{\mathrm{in}}$ also divides $b$, and every prime power in $d$ supported on a prime divisor of $b$ occurs in $d_{\mathrm{in}}$ with its full exponent.
\end{lemma}
\begin{proof}
Factor $d$ as
\begin{equation}\label{eq:d-factored}
 d=\prod_{\ell\mid d}\ell^{v_\ell(d)},
\end{equation}
where the product ranges over its distinct prime divisors (and is $1$ if $d=1$). Define
\begin{align}
 d_{\mathrm{in}}&=\prod_{\substack{\ell\mid d\\\ell\mid b}}\ell^{v_\ell(d)},\label{eq:din-def}\\
 d_{\mathrm{out}}&=\prod_{\substack{\ell\mid d\\\ell\nmid b}}\ell^{v_\ell(d)}.\label{eq:dout-def}
\end{align}
Every factor in~\eqref{eq:d-factored} appears in exactly one of the products~\eqref{eq:din-def}--\eqref{eq:dout-def}; hence their product is $d$. No prime divides both products, so their gcd is $1$. If a prime divided both $d_{\mathrm{out}}$ and $b$, it would have to satisfy simultaneously $\ell\nmid b$ (from~\eqref{eq:dout-def}) and $\ell\mid b$, which is impossible. Thus $\gcd(d_{\mathrm{out}},b)=1$. Uniqueness follows from the requirement that each prime-power factor of $d$ be assigned in full according to whether its prime divides $b$.
\end{proof}

\begin{lemma}[Explicit Bézout choice of the auxiliary integer]\label{lem:m-mixed}
Set
\begin{equation}\label{eq:M-mixed}
 M=q\,d_{\mathrm{out}}.
\end{equation}
There exists a positive integer $m$ such that
\begin{equation}\label{eq:m-conditions}
 p\mid m,\qquad q\nmid m,\qquad d_{\mathrm{out}}\mid(m-1).
\end{equation}
Specifically, choose a positive integer $h$ satisfying
\begin{equation}\label{eq:inverse-mixed}
 ph\equiv1\pmod M
\end{equation}
and set
\begin{equation}\label{eq:mixed-m}
 m=ph.
\end{equation}
\end{lemma}
\begin{proof}
The prime $p$ differs from $q$. Also $\gcd(p,d_{\mathrm{out}})=1$, since $p\mid b$ but $\gcd(d_{\mathrm{out}},b)=1$. As $\gcd(q,d_{\mathrm{out}})=1$ for the same reason,
\[
 \gcd(p,M)=\gcd(p,q\,d_{\mathrm{out}})=1.
\]
Bézout's identity therefore supplies integers $h_0,z_0$ with
\begin{equation}\label{eq:bezout-mixed}
 p h_0+Mz_0=1.
\end{equation}
If $h_0\le0$, add a sufficiently large positive multiple of $M$ to $h_0$ and subtract the same multiple of $p$ from $z_0$. The equality in~\eqref{eq:bezout-mixed} remains valid. Thus $h$ may be chosen positive, and~\eqref{eq:inverse-mixed} holds. For $m=ph$,
\begin{align*}
 m&=ph &&\text{by definition},\\
 m&\equiv1\pmod M &&\text{by~\eqref{eq:inverse-mixed}}.
\end{align*}
The first equality gives $p\mid m$. Since $M=q\,d_{\mathrm{out}}$, the second gives both
\[
 m\equiv1\pmod q,\qquad m\equiv1\pmod{d_{\mathrm{out}}}.
\]
The first of these congruences implies $q\nmid m$ (because $q\ge2$), and the second says $d_{\mathrm{out}}\mid(m-1)$. All three requirements follow. If $d_{\mathrm{out}}=1$, then $M=q$ and no nontrivial congruence modulo $d_{\mathrm{out}}$ is required.
\end{proof}

\begin{lemma}[An explicit sufficiently large exponent]\label{lem:k-mixed}
For every $N\ge1$ there exists a positive integer $k$ such that
\begin{equation}\label{eq:k-cond-mixed}
 b^k\ge N,\qquad
 k a_i>v_{p_i}(T)\ (1\le i\le r),\qquad
 d_{\mathrm{in}}\mid b^k.
\end{equation}
For any such $k$, put
\begin{equation}\label{eq:ns-mixed}
 n_0=b^k,\qquad n_1=b^k m,
\end{equation}
where $m$ is defined by Lemma~\ref{lem:m-mixed}. Then
\begin{equation}\label{eq:n-mixed-props}
 n_0,n_1\ge N,\qquad
 v_{p_i}(n_j)>v_{p_i}(T)\ (i=1,\ldots,r;\ j=0,1),
\end{equation}
and
\begin{equation}\label{eq:d-divides-diff}
 d\mid(n_1-n_0).
\end{equation}
\end{lemma}
\begin{proof}
Because $b\ge2$, the powers $b^k$ are unbounded; thus $b^k\ge N$ once $k$ is large enough. For every fixed $i$, since $a_i\ge1$, the inequality
\[
 k a_i>v_{p_i}(T)
\]
holds for all integers
\[
 k\ge \left\lfloor\frac{v_{p_i}(T)}{a_i}\right\rfloor+1.
\]
Next, factor $d_{\mathrm{in}}=\prod_{\ell\mid d_{\mathrm{in}}}\ell^{e_\ell}$. Each such $\ell$ divides $b$, so $v_\ell(b)\ge1$. By Lemma~\ref{lem:vp},
\[
 v_\ell(b^k)=k\,v_\ell(b).
\]
Therefore
\[
 k\ge\left\lceil\frac{e_\ell}{v_\ell(b)}\right\rceil
 \quad\Longrightarrow\quad v_\ell(b^k)\ge e_\ell.
\]
Choosing $k$ at least as large as all finitely many displayed lower bounds, and sufficiently large that $b^k\ge N$, proves~\eqref{eq:k-cond-mixed}. When $d_{\mathrm{in}}=1$, its prime-indexed bounds are absent.

Now $m\ge1$, so
\[
 n_1=b^km\ge b^k=n_0\ge N.
\]
For every prime $p_i\mid b$,
\begin{align*}
 v_{p_i}(n_0)&=v_{p_i}(b^k)=k a_i>v_{p_i}(T),\\
 v_{p_i}(n_1)&=v_{p_i}(b^km)=k a_i+v_{p_i}(m)
 \ge k a_i>v_{p_i}(T),
\end{align*}
where both identities follow from Lemma~\ref{lem:vp}, and the second inequality uses $v_{p_i}(m)\ge0$.

Finally, subtract the two constructed indices:
\begin{equation}\label{eq:diff-expanded}
 n_1-n_0=b^km-b^k=b^k(m-1).
\end{equation}
The factor $b^k$ is divisible by $d_{\mathrm{in}}$, by~\eqref{eq:k-cond-mixed}. The factor $(m-1)$ is divisible by $d_{\mathrm{out}}$, by~\eqref{eq:m-conditions}. Hence the product on the right of~\eqref{eq:diff-expanded} is divisible by $d_{\mathrm{in}}d_{\mathrm{out}}=d$. This proves~\eqref{eq:d-divides-diff}.
\end{proof}

\begin{lemma}[Exact unshifted endpoint calculations]\label{lem:unshifted-mixed}
For the indices~\eqref{eq:ns-mixed},
\begin{align}
 \nu_b(n_0^{n_0})&=kn_0,& U_b(n_0^{n_0})&=1,&\mathfrak S_b(n_0)&=1,\label{eq:unshifted0}\\
 \nu_b(n_1^{n_1})&=kn_1,& U_b(n_1^{n_1})&=m^{n_1},&p&\mid\mathfrak S_b(n_1).\label{eq:unshifted1}
\end{align}
\end{lemma}
\begin{proof}
The first index is $n_0=b^k$. Therefore
\begin{align*}
 n_0^{n_0}&=(b^k)^{n_0} &&\text{by substitution}\\
 &=b^{kn_0} &&\text{by the exponent law}.
\end{align*}
This integer contains exactly $kn_0$ complete factors of $b$, since division by $b^{kn_0}$ produces the integer $1$, and $b\nmid1$. Hence $\nu_b(n_0^{n_0})=kn_0$ and $U_b(n_0^{n_0})=1$. As $1$ is a valid base-$b$ digit, $\mathfrak S_b(n_0)=1$.

For the second index, $n_1=b^km$. The direct power expansion is
\begin{equation}\label{eq:power-n1}
 n_1^{n_1}=(b^km)^{n_1}=b^{kn_1}m^{n_1}.
\end{equation}
It is necessary to establish that $m^{n_1}$ has no further complete factor of $b$; the formula~\eqref{eq:power-n1} alone does not suffice. Because $q\mid b$ and $q\nmid m$ by~\eqref{eq:m-conditions},
\[
 v_q(m^{n_1})=n_1v_q(m)=0.
\]
If $b\mid m^{n_1}$, then necessarily $q\mid m^{n_1}$, which contradicts the displayed valuation. Thus $b\nmid m^{n_1}$. Consequently the maximal number of factors $b$ in~\eqref{eq:power-n1} is exactly $kn_1$, and
\[
 \nu_b(n_1^{n_1})=kn_1,\qquad
 U_b(n_1^{n_1})=\frac{b^{kn_1}m^{n_1}}{b^{kn_1}}=m^{n_1}.
\]
Since $p\mid m$, it follows that $p\mid m^{n_1}=U_b(n_1^{n_1})$. Lemma~\ref{lem:modp} transfers that divisibility to $\mathfrak S_b(n_1)$. This proves~\eqref{eq:unshifted1}.
\end{proof}

\begin{theorem}[Constructive mixed-prime obstruction]\label{thm:mixed}
If $b$ has at least two distinct prime divisors, then for every $T,N\ge1$ there exist $n_0,n_1\ge N$ such that at least one of
\begin{equation}\label{eq:two-fails}
 \mathfrak S_b(n_0+T)=\mathfrak S_b(n_0),\qquad
 \mathfrak S_b(n_1+T)=\mathfrak S_b(n_1)
\end{equation}
is false. In particular $\mathfrak S_b$ is not eventually periodic.
\end{theorem}
\begin{proof}
Choose $p,a,c,d,q,d_{\mathrm{in}},d_{\mathrm{out}},m,k,n_0,n_1$ exactly as in~\eqref{eq:pchoice},~\eqref{eq:qchoice}, Lemmas~\ref{lem:splitd}, \ref{lem:m-mixed}, and \ref{lem:k-mixed}. Their conditions have been established for every input $b,T,N$ in the theorem.

The two original digit states are distinguished by divisibility by $p$:
\begin{equation}\label{eq:orig-status-proof}
 p\nmid\mathfrak S_b(n_0)\quad\text{because }\mathfrak S_b(n_0)=1,
 \qquad p\mid\mathfrak S_b(n_1)
\end{equation}
by Lemma~\ref{lem:unshifted-mixed}. On the other hand, Lemma~\ref{lem:k-mixed} proves both the strict valuation hypotheses
\[
 v_{p_i}(n_j)>v_{p_i}(T)\qquad(i=1,\ldots,r;\ j=0,1)
\]
and the difference condition $d\mid(n_1-n_0)$. Therefore Proposition~\ref{prop:pair} applies and yields
\begin{equation}\label{eq:shift-status-proof}
 p\mid\mathfrak S_b(n_0+T)\iff p\mid\mathfrak S_b(n_1+T).
\end{equation}
Suppose both equalities in~\eqref{eq:two-fails} were true. Replacing each shifted digit by its unshifted counterpart in~\eqref{eq:shift-status-proof} would give
\[
 p\mid\mathfrak S_b(n_0)\iff p\mid\mathfrak S_b(n_1),
\]
contradicting~\eqref{eq:orig-status-proof}. Hence it is impossible for both equalities in~\eqref{eq:two-fails} to hold. At least one of the two indices, each at least $N$, violates the proposed period $T$.

The variables $T$ and $N$ were arbitrary. Therefore the construction proves
\[
 \forall T\in\N\;\forall N\in\N\;\exists n\ge N:
 \quad\mathfrak S_b(n+T)\ne\mathfrak S_b(n),
\]
which is~\eqref{eq:logicaltarget}. The sequence is not eventually periodic.
\end{proof}

\begin{remark}[Precisely what the construction uses]
The prime $p$ determines the smallest ratio $v_p(T)/v_p(b)$ and therefore controls the trailing-zero exponent after shifting. The other prime $q$ prevents the unshifted $m$-component from having a complete factor of $b$. The difference modulus $d$ is determined by the equality of two remainders, not selected after observing the answer. These are the only structural roles of the two primes. No step assumes that $T$ is coprime to $b$, that $b$ is square-free, or that any minimizing prime is unique.
\end{remark}

\section{A unit-congruence lemma for prime powers}
The next section treats odd prime powers without importing the previously established prime-power classification. A standard fact about units modulo a prime power is included with proof, because its exact exponent is used in two separate lines of the argument.

\begin{lemma}[Euler congruence, with the exponent specified]\label{lem:euler}
Let $p$ be a prime, $a\ge1$, and $w\in\N$ with $p\nmid w$. Then
\begin{equation}\label{eq:euler}
 w^{p^{a-1}(p-1)}\equiv1\pmod{p^a}.
\end{equation}
In particular, if $E$ is a multiple of $p^{a-1}(p-1)$, then
\begin{equation}\label{eq:euler-mult}
 w^E\equiv1\pmod{p^a}.
\end{equation}
\end{lemma}
\begin{proof}
Among the integers $1,2,\ldots,p^a$, precisely the $p^{a-1}$ multiples
\[
 p,2p,3p,\ldots,p^{a-1}p
\]
are divisible by $p$. Therefore the set $R$ of positive residues at most $p^a$ and coprime to $p$ has cardinality
\begin{equation}\label{eq:units-number}
 |R|=p^a-p^{a-1}=p^{a-1}(p-1).
\end{equation}
Multiplication by $w$ modulo $p^a$ permutes $R$: if $wr_1\equiv wr_2\pmod{p^a}$, then $r_1\equiv r_2\pmod{p^a}$ because $\gcd(w,p^a)=1$ and $w$ has a multiplicative inverse. Thus the product of the residues in $R$ satisfies
\begin{equation}\label{eq:unit-product}
 \prod_{r\in R}r\equiv\prod_{r\in R}(wr)
 =w^{|R|}\prod_{r\in R}r\pmod{p^a}.
\end{equation}
Every factor $r$ in the product is coprime to $p^a$, hence their product is invertible modulo $p^a$. Cancelling the product in~\eqref{eq:unit-product} gives $w^{|R|}\equiv1\pmod{p^a}$. Substitute~\eqref{eq:units-number} to obtain~\eqref{eq:euler}. If $E=h\,p^{a-1}(p-1)$, raise the congruence to the $h$th power to obtain~\eqref{eq:euler-mult}.
\end{proof}

\begin{lemma}[Elementary totient formula for odd moduli]\label{lem:phi}
For a positive integer $D$, define $\varphi(D)$ as the number of integers $1\le x\le D$ coprime to $D$, with $\varphi(1)=1$. If
\[
 D=\prod_{j=1}^{m}\ell_j^{f_j}
\]
with distinct primes $\ell_j$ and $f_j\ge1$, then
\begin{equation}\label{eq:totient-factor}
 \varphi(D)=\prod_{j=1}^{m}\ell_j^{f_j-1}(\ell_j-1).
\end{equation}
If $\gcd(w,D)=1$, then
\begin{equation}\label{eq:totient-euler}
 w^{\varphi(D)}\equiv1\pmod D.
\end{equation}
\end{lemma}
\begin{proof}
For each prime power $\ell^f$, exactly $\ell^{f-1}$ of the integers $1,\ldots,\ell^f$ are divisible by $\ell$. Hence exactly $\ell^f-\ell^{f-1}=\ell^{f-1}(\ell-1)$ are coprime to $\ell^f$. The Chinese remainder theorem identifies every residue class modulo $D$ uniquely with one tuple of residue classes modulo the pairwise coprime prime powers $\ell_j^{f_j}$. A class is coprime to $D$ precisely when every component is coprime to its prime power. Multiplication of the corresponding counts gives~\eqref{eq:totient-factor}. The same multiplication-permutation argument as in~\eqref{eq:unit-product}, now using all $\varphi(D)$ invertible residue classes modulo $D$, establishes~\eqref{eq:totient-euler}. For $D=1$ every integer is congruent to every other integer modulo $1$, so the congruence is automatic, and the stipulated value $\varphi(1)=1$ is consistent with the empty product in~\eqref{eq:totient-factor}.
\end{proof}

\section{Case II: odd prime-power bases}
Let
\begin{equation}\label{eq:oddprimebase}
 b=p^a,\qquad p\ge3\text{ prime},\quad a\ge1.
\end{equation}
There is only one prime in the factorization of $b$, so the minimizing choice in~\eqref{eq:pchoice} is necessarily this prime. Fix arbitrary $T,N\ge1$ and define
\begin{equation}\label{eq:odd-prime-data}
 c=v_p(T),\qquad d=\frac a{\gcd(a,c)},\qquad
 d_{\mathrm{in}}=p^{v_p(d)},\qquad
 d_{\mathrm{out}}=\frac d{d_{\mathrm{in}}}.
\end{equation}
The integer $d_{\mathrm{out}}$ is coprime to $p$, since its $p$-power factor was removed in full. Define
\begin{equation}\label{eq:L-odd}
 M=\operatorname{lcm}(p-1,d_{\mathrm{out}}).
\end{equation}
Then $\gcd(M,p)=1$: the integer $p-1$ is coprime to $p$, and $d_{\mathrm{out}}$ is also coprime to $p$; no prime divisor of $M$ is $p$.

\begin{lemma}[An explicit unit separating the original digits]\label{lem:m-odd}
There exists an integer $m\ge1$ satisfying
\begin{equation}\label{eq:m-odd-properties}
 m\equiv2\pmod p,\qquad m\equiv1\pmod M.
\end{equation}
In particular,
\begin{equation}\label{eq:m-odd-consequences}
 p\nmid m,\qquad p-1\mid(m-1),\qquad d_{\mathrm{out}}\mid(m-1).
\end{equation}
\end{lemma}
\begin{proof}
Because $\gcd(M,p)=1$, Bézout's identity gives integers $h,z$ satisfying
\[
 Mh+pz=1.
\]
Choose $h$ to be a positive representative of the same residue class modulo $p$, and set
\begin{equation}\label{eq:m-odd-explicit}
 m=1+Mh.
\end{equation}
By construction $m\equiv1\pmod M$. Reducing the Bézout identity modulo $p$ gives $Mh\equiv1\pmod p$, and therefore
\[
 m=1+Mh\equiv1+1=2\pmod p.
\]
Because $p\ge3$, the residue $2$ is not zero modulo $p$, hence $p\nmid m$. Since both $p-1$ and $d_{\mathrm{out}}$ divide $M$, both divide $m-1=Mh$. The conclusions follow.
\end{proof}

\begin{lemma}[Odd-prime two-index construction]\label{lem:oddindices}
\leavevmode\par\noindent For $m$ as in Lemma~\ref{lem:m-odd}, there is $k\ge1$ such that
\begin{equation}\label{eq:k-odd}
 p^{ak}\ge N,\qquad ak\ge c+a,\qquad
 d_{\mathrm{in}}\mid p^{ak}.
\end{equation}
With
\begin{equation}\label{eq:oddindices}
 n_0=p^{ak},\qquad n_1=p^{ak}m,
\end{equation}
one has
\begin{align}
 &n_0,n_1\ge N,\qquad v_p(n_0)=v_p(n_1)=ak>c,\label{eq:oddind-vals}\\
 &d\mid(n_1-n_0),\label{eq:oddind-diff}\\
 &p^{a-1}(p-1)\mid(n_1-n_0).\label{eq:oddind-phi}
\end{align}
\end{lemma}
\begin{proof}
The lower bound $p^{ak}\ge N$ holds for large $k$. The condition $ak\ge c+a$ also holds for large $k$ because $a\ge1$. Since $d_{\mathrm{in}}$ is a fixed power of $p$, it divides $p^{ak}$ when $ak\ge v_p(d_{\mathrm{in}})$. Choose $k$ at least as large as all three thresholds. From~\eqref{eq:oddindices} and $m\ge1$,
\[
 n_1=p^{ak}m\ge p^{ak}=n_0\ge N.
\]
Since $p\nmid m$, Lemma~\ref{lem:vp} gives
\[
 v_p(n_1)=v_p(p^{ak})+v_p(m)=ak+0=ak=v_p(n_0).
\]
The inequality $ak\ge c+a>c$ gives~\eqref{eq:oddind-vals}. Next,
\begin{equation}\label{eq:odd-difference}
 n_1-n_0=p^{ak}(m-1).
\end{equation}
The factor $p^{ak}$ is divisible by $d_{\mathrm{in}}$, and $m-1$ is divisible by $d_{\mathrm{out}}$, so $d=d_{\mathrm{in}}d_{\mathrm{out}}$ divides the difference. This proves~\eqref{eq:oddind-diff}. Finally $ak\ge a-1$ implies $p^{a-1}\mid p^{ak}$, while $p-1\mid m-1$ by~\eqref{eq:m-odd-consequences}. The product $p^{a-1}(p-1)$ therefore divides~\eqref{eq:odd-difference}, proving~\eqref{eq:oddind-phi}.
\end{proof}

\begin{lemma}[Distinct unshifted digits modulo $p$]\label{lem:odd-original}
The indices~\eqref{eq:oddindices} satisfy
\begin{equation}\label{eq:odd-original}
 \mathfrak S_{p^a}(n_0)\equiv1\pmod p,
 \qquad \mathfrak S_{p^a}(n_1)\equiv2\pmod p.
\end{equation}
\end{lemma}
\begin{proof}
Since $n_0=(p^a)^k=b^k$, the calculation of~\eqref{eq:unshifted0} gives
\[
 U_b(n_0^{n_0})=1,\qquad\mathfrak S_b(n_0)=1.
\]
For $n_1=b^km$, write
\[
 n_1^{n_1}=b^{kn_1}m^{n_1}.
\]
Because $p\nmid m$ and $b=p^a$, no factor $b$ divides $m^{n_1}$. Therefore the trailing-zero exponent is exactly $kn_1$ and
\begin{equation}\label{eq:odd-U}
 U_b(n_1^{n_1})=m^{n_1}.
\end{equation}
Reduce the exponent $n_1$ modulo $p-1$. Since $p\equiv1\pmod{p-1}$,
\[
 p^{ak}\equiv1\pmod{p-1}.
\]
Since $m\equiv1\pmod{p-1}$ by~\eqref{eq:m-odd-consequences}, multiplication gives
\begin{equation}\label{eq:odd-exponent1}
 n_1=p^{ak}m\equiv1\cdot1=1\pmod{p-1}.
\end{equation}
There is consequently an integer $z\ge0$ with $n_1=1+z(p-1)$. By Lemma~\ref{lem:euler} with exponent $a=1$,
\[
 m^{p-1}\equiv1\pmod p.
\]
Apply this to~\eqref{eq:odd-U}:
\begin{align*}
 U_b(n_1^{n_1})
 &=m^{n_1} &&\text{by~\eqref{eq:odd-U}}\\
 &=m^{1+z(p-1)} &&\text{by~\eqref{eq:odd-exponent1}}\\
 &=m(m^{p-1})^z &&\text{by the exponent law}\\
 &\equiv m\cdot1^z\equiv m\equiv2\pmod p
 &&\text{by the congruence and~\eqref{eq:m-odd-properties}}.
\end{align*}
Finally~\eqref{eq:last} gives $\mathfrak S_b(n_1)\equiv U_b(n_1^{n_1})\pmod p$, proving the second congruence in~\eqref{eq:odd-original}. Since $p\ge3$, the residues $1$ and $2$ are distinct modulo $p$.
\end{proof}

\begin{lemma}[Equality of the entire shifted digits]\label{lem:odd-shifted}
With $y_0=n_0+T$ and $y_1=n_1+T$,
\begin{equation}\label{eq:odd-shifted}
 \mathfrak S_{p^a}(y_0)=\mathfrak S_{p^a}(y_1).
\end{equation}
\end{lemma}
\begin{proof}
The strict valuations~\eqref{eq:oddind-vals} and Lemma~\ref{lem:sum} give
\begin{equation}\label{eq:odd-yvals}
 v_p(y_0)=v_p(n_0+T)=c,
 \qquad v_p(y_1)=v_p(n_1+T)=c.
\end{equation}
Thus there are positive integers $w_0,w_1$, each coprime to $p$, such that
\begin{equation}\label{eq:odd-y-decomp}
 y_0=p^c w_0,\qquad y_1=p^c w_1.
\end{equation}
First, the remainders of $cy_0$ and $cy_1$ upon division by $a$ are equal. Subtraction gives
\[
 y_1-y_0=(n_1+T)-(n_0+T)=n_1-n_0.
\]
By~\eqref{eq:oddind-diff}, $d\mid(n_1-n_0)$. Lemma~\ref{lem:d} therefore yields
\begin{equation}\label{eq:odd-r-common}
 r:=\remd{a}{cy_0}=\remd{a}{cy_1},\qquad0\le r<a.
\end{equation}
Since $b=p^a$ and $v_p(y_j)=c$, the exponent of $b$ in $y_j^{y_j}$ is $\lfloor cy_j/a\rfloor$, by~\eqref{eq:zero-formula}. Hence
\begin{align}
 U_b(y_j^{y_j})
 &=\frac{(p^cw_j)^{y_j}}{(p^a)^{\lfloor cy_j/a\rfloor}}
 &&\text{by~\eqref{eq:U} and~\eqref{eq:odd-y-decomp}}\notag\\
 &=\frac{p^{cy_j}w_j^{y_j}}{p^{a\lfloor cy_j/a\rfloor}}
 &&\text{by the power law}\notag\\
 &=p^{cy_j-a\lfloor cy_j/a\rfloor}w_j^{y_j}
 &&\text{by cancelling the denominator}\notag\\
 &=p^r w_j^{y_j}
 &&\text{by~\eqref{eq:odd-r-common}}.\label{eq:odd-U-shifted}
\end{align}
The same $r$ occurs for $j=0$ and $j=1$.

Next compare the two unit factors $w_j$ modulo $p^a$. From~\eqref{eq:odd-y-decomp},
\begin{align*}
 w_1-w_0
 &=\frac{y_1-y_0}{p^c} &&\text{because }y_j=p^cw_j\\
 &=\frac{n_1-n_0}{p^c} &&\text{by cancellation of }T\\
 &=p^{ak-c}(m-1) &&\text{by~\eqref{eq:odd-difference}}.
\end{align*}
The exponent $ak-c$ is at least $a$, by~\eqref{eq:k-odd}. Therefore
\begin{equation}\label{eq:odd-unit-cong}
 p^a\mid(w_1-w_0),\qquad w_1\equiv w_0\pmod{p^a}.
\end{equation}
Raising congruent integers to the same positive power preserves the congruence; consequently
\begin{equation}\label{eq:odd-pow1}
 w_1^{y_0}\equiv w_0^{y_0}\pmod{p^a}.
\end{equation}

The exponents $y_1$ and $y_0$ must also be compared. By~\eqref{eq:oddind-phi},
\begin{equation}\label{eq:odd-expdiff}
 p^{a-1}(p-1)\mid(y_1-y_0),
\end{equation}
since $y_1-y_0=n_1-n_0$. Write $y_1-y_0=H p^{a-1}(p-1)$ with $H\ge0$ (the difference is nonnegative because $m\ge1$). Since $p\nmid w_1$, Lemma~\ref{lem:euler} implies
\[
 w_1^{p^{a-1}(p-1)}\equiv1\pmod{p^a}.
\]
It follows that
\begin{align}
 w_1^{y_1}
 &=w_1^{y_0+Hp^{a-1}(p-1)}\notag\\
 &=w_1^{y_0}\left(w_1^{p^{a-1}(p-1)}\right)^H\notag\\
 &\equiv w_1^{y_0}\cdot1^H
 \equiv w_1^{y_0}\pmod{p^a}.\label{eq:odd-pow2}
\end{align}
Combine~\eqref{eq:odd-pow1} with~\eqref{eq:odd-pow2}:
\begin{equation}\label{eq:odd-power-cong}
 w_1^{y_1}\equiv w_1^{y_0}\equiv w_0^{y_0}\pmod{p^a}.
\end{equation}
Multiply~\eqref{eq:odd-power-cong} by $p^r$, which is the same factor at both endpoints by~\eqref{eq:odd-r-common}. Equation~\eqref{eq:odd-U-shifted} yields
\[
 U_b(y_1^{y_1})\equiv U_b(y_0^{y_0})\pmod{p^a}.
\]
The modulus $p^a$ is exactly $b$, so the unique nonzero residues $L_b(y_1^{y_1})$ and $L_b(y_0^{y_0})$ in $\{1,\ldots,b-1\}$ are equal. This is~\eqref{eq:odd-shifted}.
\end{proof}

\begin{theorem}[Odd-prime-power nonperiodicity]\label{thm:odd-nonperiod}
For every odd prime $p$ and every integer $a\ge1$, the sequence $\mathfrak S_{p^a}(n)$ is not eventually periodic.
\end{theorem}
\begin{proof}
Let $T,N\ge1$ be arbitrary. Construct $m,k,n_0,n_1$ by Lemmas~\ref{lem:m-odd} and~\ref{lem:oddindices}. The unshifted digits satisfy
\[
 \mathfrak S_{p^a}(n_0)\equiv1\pmod p,
 \qquad\mathfrak S_{p^a}(n_1)\equiv2\pmod p
\]
by Lemma~\ref{lem:odd-original}, while the shifted digits are exactly equal:
\[
 \mathfrak S_{p^a}(n_0+T)=\mathfrak S_{p^a}(n_1+T)
\]
by Lemma~\ref{lem:odd-shifted}. If the proposed period $T$ held at both $n_0$ and $n_1$, then the two unshifted digits would be equal. Reducing that equality modulo $p$ would force $1\equiv2\pmod p$, which is impossible for a prime $p\ge3$. Thus at least one of the two indices is a failure of the proposed period. Both indices are at least $N$, and $T,N$ were arbitrary. Condition~\eqref{eq:logicaltarget} follows.
\end{proof}

\section{Case III(a): powers of two with non-power-of-two exponents}
Here the base has the form
\begin{equation}\label{eq:2a}
 b=2^a,\qquad a\ge1,
\end{equation}
and $a$ is \emph{not} a power of two. By unique factorization, this is equivalent to the existence of an odd prime dividing $a$. Let $\ell$ be the largest odd prime divisor of $a$, and put
\begin{equation}\label{eq:largest-odd}
 e=v_\ell(a)\ge1.
\end{equation}
Fix arbitrary $T,N\ge1$, and set
\begin{equation}\label{eq:even-data}
 c=v_2(T),\quad d=\frac a{\gcd(a,c)},\quad
 d_{\mathrm{in}}=2^{v_2(d)},\quad
 D=\frac d{d_{\mathrm{in}}}.
\end{equation}
Thus $D$ is the odd part of $d$. In particular $D\mid a$ and $\gcd(D,2)=1$.

\begin{lemma}[A useful exponent avoiding the largest odd factor]\label{lem:j-even}
Set
\begin{equation}\label{eq:j-choice}
 j=\varphi(D),\qquad\varphi(1)=1.
\end{equation}
Then
\begin{equation}\label{eq:j-two-properties}
 2^j\equiv1\pmod D,
 \qquad \ell^e\nmid j.
\end{equation}
\end{lemma}
\begin{proof}
The first congruence follows from Lemma~\ref{lem:phi}: $D$ is odd, so $\gcd(2,D)=1$. If $D=1$ the congruence is automatic.

To establish the second assertion, factor the odd integer $D$ as
\[
 D=\prod_{q\mid D}q^{f_q}.
\]
Every prime $q\mid D$ also divides $a$, because $D\mid a$. The maximality of $\ell$ in~\eqref{eq:largest-odd} implies $q\le\ell$ for each such $q$. Lemma~\ref{lem:phi} gives the exact product
\begin{equation}\label{eq:phiD}
 j=\varphi(D)=\prod_{q\mid D}q^{f_q-1}(q-1).
\end{equation}
There are two possibilities.

\smallskip\noindent\emph{First possibility: $\ell\nmid D$.}
Every prime $q$ in~\eqref{eq:phiD} is strictly smaller than $\ell$. Hence $\ell\nmid q$, and $1\le q-1<\ell$ gives $\ell\nmid(q-1)$. Neither factor $q^{f_q-1}$ nor $(q-1)$ is divisible by $\ell$. Their product $j$ is not divisible by $\ell$, so certainly $\ell^e\nmid j$.

\smallskip\noindent\emph{Second possibility: $\ell\mid D$.}
Let $f=v_\ell(D)$. Since $D\mid a$, one has $1\le f\le e$. Separate the factor with $q=\ell$ from~\eqref{eq:phiD}:
\[
 j=\ell^{f-1}(\ell-1)
 \prod_{\substack{q\mid D\\q<\ell}}q^{f_q-1}(q-1).
\]
As in the first possibility, no factor in the product over $q<\ell$ is divisible by $\ell$, and $\ell\nmid(\ell-1)$. Therefore
\[
 v_\ell(j)=f-1\le e-1<e,
\]
which proves $\ell^e\nmid j$.

If $D=1$, then $j=1$ and the first possibility applies directly. Thus~\eqref{eq:j-two-properties} holds in every case.
\end{proof}

\begin{lemma}[The two even-base indices]\label{lem:2a-indices}
For every $N\ge1$ there exists $k\ge1$ such that
\begin{equation}\label{eq:2a-k}
 2^{ak}\ge N,\qquad ak>c,\qquad d_{\mathrm{in}}\mid 2^{ak}.
\end{equation}
Set
\begin{equation}\label{eq:2a-n}
 n_0=2^{ak},\qquad n_1=2^{ak+j},
\end{equation}
where $j$ is chosen by~\eqref{eq:j-choice}. Then
\begin{equation}\label{eq:2a-properties}
 n_0,n_1\ge N,\quad v_2(n_0),v_2(n_1)>c,\quad d\mid(n_1-n_0).
\end{equation}
\end{lemma}
\begin{proof}
Because $a\ge1$ and the powers of two are unbounded, the first two inequalities of~\eqref{eq:2a-k} hold for large $k$. The third holds whenever $ak\ge v_2(d_{\mathrm{in}})$. Select $k$ satisfying all three. Since $j\ge1$,
\[
 n_1=2^{ak+j}\ge2^{ak}=n_0\ge N.
\]
The valuations are
\[
 v_2(n_0)=ak>c,
 \qquad v_2(n_1)=ak+j>c.
\]
For the difference, perform the factorization
\begin{equation}\label{eq:2a-diff}
 n_1-n_0=2^{ak+j}-2^{ak}=2^{ak}(2^j-1).
\end{equation}
By~\eqref{eq:2a-k}, $d_{\mathrm{in}}\mid2^{ak}$. By~\eqref{eq:j-two-properties}, $D\mid(2^j-1)$. Hence their product $d=d_{\mathrm{in}}D$ divides~\eqref{eq:2a-diff}. This establishes~\eqref{eq:2a-properties}.
\end{proof}

\begin{lemma}[The unshifted digits have opposite parity]\label{lem:2a-unshift}
For the indices~\eqref{eq:2a-n},
\begin{equation}\label{eq:2a-status}
 \mathfrak S_{2^a}(n_0)=1,\qquad 2\mid\mathfrak S_{2^a}(n_1).
\end{equation}
\end{lemma}
\begin{proof}
Since $n_0=(2^a)^k=b^k$, exactly the computation from~\eqref{eq:unshifted0} gives $\mathfrak S_b(n_0)=1$.

The number $n_1$ is the pure power $2^{ak+j}$. Therefore
\begin{equation}\label{eq:2a-power}
 n_1^{n_1}=\left(2^{ak+j}\right)^{n_1}=2^{(ak+j)n_1}.
\end{equation}
By~\eqref{eq:zero-formula} with the single prime $2$ and exponent $a$, the number of complete factors $2^a$ in~\eqref{eq:2a-power} is
\begin{equation}\label{eq:2a-zeros}
 \nu_b(n_1^{n_1})=\left\lfloor\frac{(ak+j)n_1}{a}\right\rfloor.
\end{equation}
After deleting them the remaining integer is
\begin{align}
 U_b(n_1^{n_1})
 &=\frac{2^{(ak+j)n_1}}{(2^a)^{\lfloor(ak+j)n_1/a\rfloor}}\notag\\
 &=2^{(ak+j)n_1-a\lfloor(ak+j)n_1/a\rfloor}\notag\\
 &=2^{r_1},\qquad
 r_1=\remd{a}{(ak+j)n_1}.\label{eq:2a-rem}
\end{align}
Because $ak n_1=a(kn_1)$ is divisible by $a$,
\begin{equation}\label{eq:r-simplifies}
 r_1=\remd{a}{j n_1}.
\end{equation}
The remainder $r_1$ is nonzero. Suppose instead that $r_1=0$. By the defining property of remainders, equation~\eqref{eq:r-simplifies} would imply
\begin{equation}\label{eq:absurd-div}
 a\mid j n_1.
\end{equation}
Since $\ell^e\mid a$ by~\eqref{eq:largest-odd},~\eqref{eq:absurd-div} would give $\ell^e\mid j n_1$. But $n_1$ is a power of two and $\ell$ is odd, so $\gcd(n_1,\ell^e)=1$. Euclid's lemma then forces $\ell^e\mid j$, contradicting Lemma~\ref{lem:j-even}. Hence $r_1\ne0$.

By~\eqref{eq:rem-range}, $0\le r_1<a$. Together with $r_1\ne0$ this gives
\[
 1\le r_1\le a-1.
\]
Consequently $U_b(n_1^{n_1})=2^{r_1}$ is even, and moreover $2^{r_1}<2^a=b$, so it is itself the last nonzero digit. Thus $\mathfrak S_b(n_1)=2^{r_1}$ is even, proving~\eqref{eq:2a-status}.
\end{proof}

\begin{theorem}[Nonperiodicity for nonexceptional powers of two]\label{thm:2a-negative}
If $a\ge1$ is not a power of two, then $\mathfrak S_{2^a}(n)$ is not eventually periodic.
\end{theorem}
\begin{proof}
Let $T,N\ge1$ be arbitrary, and construct $n_0,n_1$ by Lemmas~\ref{lem:j-even} and~\ref{lem:2a-indices}. The original digits are of opposite parity by Lemma~\ref{lem:2a-unshift}:
\[
 2\nmid\mathfrak S_b(n_0),\qquad 2\mid\mathfrak S_b(n_1).
\]
The hypotheses of Proposition~\ref{prop:pair} hold with $p=2$, because both indices have $2$-adic valuation greater than $c=v_2(T)$ and their difference is divisible by $d$. That proposition gives
\[
 2\mid\mathfrak S_b(n_0+T)\iff
 2\mid\mathfrak S_b(n_1+T).
\]
If both original digits were unchanged under the shift by $T$, then the two shifted parity statuses would have to be opposite, a contradiction. At least one index from the pair, both at least $N$, violates the proposed period. Since $T,N$ were arbitrary,~\eqref{eq:logicaltarget} follows. Hence the sequence is not eventually periodic.
\end{proof}

\section{Case III(b): direct periodicity in exceptional bases}
Let
\begin{equation}\label{eq:positive-parameters}
 s\in\Z_{\ge0},\qquad t=2^s,\qquad b=2^t.
\end{equation}
The goal is to verify the exact equality $\mathfrak S_b(n+b)=\mathfrak S_b(n)$ for every $n\ge1$; eventual periodicity alone is weaker and will not be used as a substitute.

\begin{lemma}[Two divisibilities specific to the exponent $t=2^s$]\label{lem:t-divides-b}
For every $s\ge0$ and the parameters~\eqref{eq:positive-parameters},
\begin{equation}\label{eq:two-divisibilities}
 t\mid b,\qquad 2^{t-1}\mid b.
\end{equation}
\end{lemma}
\begin{proof}
The elementary inequality $s\le2^s=t$ holds for every $s\ge0$: it holds at $s=0$, and if $s\le2^s$ then $s+1\le2^s+1\le2^{s+1}$ because $2^s\ge1$. Thus $2^s$ divides $2^t$, which is $t\mid b$. Since $t-1\le t$, the factor $2^{t-1}$ also divides $2^t=b$.
\end{proof}

\begin{lemma}[Odd-unit congruence for powers of two]\label{lem:odd-unit2}
For every integer $t\ge2$ and every odd integer $w\ge1$,
\begin{equation}\label{eq:oddunit}
 w^{2^{t-1}}\equiv1\pmod{2^t}.
\end{equation}
Consequently, when $t\ge2$ and $b=2^t$,
\begin{equation}\label{eq:oddunit-b}
 w^b\equiv1\pmod{2^t}.
\end{equation}
\end{lemma}
\begin{proof}
For $t=2$, write $w=2z+1$ with $z\ge0$. Then
\begin{align*}
 w^2-1&=(2z+1)^2-1\\
 &=4z^2+4z\\
 &=4z(z+1),
\end{align*}
which is divisible by $4=2^2$. This proves~\eqref{eq:oddunit} for $t=2$.

Suppose the congruence is true at some $t\ge2$. Then $w^{2^{t-1}}=1+2^t z$ for an integer $z$. Square both sides:
\begin{align*}
 w^{2^t}&=(1+2^t z)^2\\
 &=1+2^{t+1}z+2^{2t}z^2.
\end{align*}
The two terms after $1$ are divisible by $2^{t+1}$, because $2t\ge t+1$ for $t\ge1$. Thus $w^{2^t}\equiv1\pmod{2^{t+1}}$, proving the induction step. The first assertion follows for all $t\ge2$.

By Lemma~\ref{lem:t-divides-b}, the exponent $b$ is a multiple of $2^{t-1}$. Raising~\eqref{eq:oddunit} to the positive integer power $b/2^{t-1}$ gives~\eqref{eq:oddunit-b}.
\end{proof}

\begin{lemma}[Lifting a congruence by repeated squaring]\label{lem:lift}
Let $A,B\ge1$ be odd integers, and suppose $e\ge2$, $h\ge0$, and
\begin{equation}\label{eq:lift-assume}
 2^e\mid(A-B).
\end{equation}
Then
\begin{equation}\label{eq:lift}
 A^{2^h}\equiv B^{2^h}\pmod{2^{e+h}}.
\end{equation}
For every integer $w\ge1$, one also has
\begin{equation}\label{eq:lift-w}
 A^{2^h w}\equiv B^{2^h w}\pmod{2^{e+h}}.
\end{equation}
\end{lemma}
\begin{proof}
Proceed by induction on $h$. At $h=0$, the statement~\eqref{eq:lift} is $A\equiv B\pmod{2^e}$, which is precisely~\eqref{eq:lift-assume}.

Suppose $A^{2^h}-B^{2^h}$ is divisible by $2^{e+h}$. Set
\[
 X=A^{2^h},\qquad Y=B^{2^h}.
\]
The integers $X,Y$ are odd because $A,B$ are odd. Therefore $X+Y$ is even and $2\mid(X+Y)$. The difference of the next powers factors exactly:
\begin{align*}
 A^{2^{h+1}}-B^{2^{h+1}}
 &=X^2-Y^2 &&\text{by the definitions of }X,Y\\
 &=(X-Y)(X+Y) &&\text{by difference of squares}.
\end{align*}
By the induction hypothesis, $2^{e+h}\mid(X-Y)$. Since $2\mid(X+Y)$, their product is divisible by $2^{e+h+1}$. This proves~\eqref{eq:lift} for $h+1$. The induction is complete.

To obtain~\eqref{eq:lift-w}, use the elementary factorization
\[
 X^w-Y^w=(X-Y)\sum_{j=0}^{w-1}X^{w-1-j}Y^j.
\]
With $X=A^{2^h}$ and $Y=B^{2^h}$, the factor $X-Y$ is divisible by $2^{e+h}$ by~\eqref{eq:lift}, so the entire right-hand side is divisible by that modulus. This is exactly~\eqref{eq:lift-w}.
\end{proof}

\begin{lemma}[The exact normalized form in base $2^t$]\label{lem:normal-2}
Write
\begin{equation}\label{eq:n-2-decomp}
 n=2^h w,\qquad h=v_2(n),\qquad w\ge1\text{ odd}.
\end{equation}
Then
\begin{align}
 \nu_{2^t}(n^n)&=\left\lfloor\frac{hn}{t}\right\rfloor,\label{eq:2-zeros}\\
 U_{2^t}(n^n)&=2^{r_n}w^n,\qquad
 r_n=hn-t\left\lfloor\frac{hn}{t}\right\rfloor,
 \quad0\le r_n<t.\label{eq:2-U}
\end{align}
\end{lemma}
\begin{proof}
The identity~\eqref{eq:n-2-decomp} gives $n^n=2^{hn}w^n$. Since $w$ is odd, the $2$-adic valuation of this integer is exactly $hn$. With $b=2^t$, Lemma~\ref{lem:zero} gives
\[
 \nu_{2^t}(n^n)=\left\lfloor\frac{v_2(n^n)}{t}\right\rfloor
 =\left\lfloor\frac{hn}{t}\right\rfloor.
\]
Divide the explicit power $2^{hn}w^n$ by $(2^t)^{\lfloor hn/t\rfloor}$:
\begin{align*}
 U_{2^t}(n^n)
 &=\frac{2^{hn}w^n}{2^{t\lfloor hn/t\rfloor}}\\
 &=2^{hn-t\lfloor hn/t\rfloor}w^n\\
 &=2^{r_n}w^n.
\end{align*}
The inequalities $0\le r_n<t$ follow from the floor inequalities as in~\eqref{eq:rem-range}.
\end{proof}

\begin{theorem}[Period $b$ for every exceptional base]\label{thm:periodic}
For $t=2^s$ and $b=2^t$,
\begin{equation}\label{eq:period-claim}
 \mathfrak S_b(n+b)=\mathfrak S_b(n)\qquad\text{for all }n\ge1.
\end{equation}
\end{theorem}
\begin{proof}
If $t=1$, then $b=2$. Every positive integer has last nonzero binary digit equal to $1$: after removing all factors $2$ the remaining integer is odd, hence congruent to $1$ modulo $2$. Thus $\mathfrak S_2(n)=1$ for every $n$, and~\eqref{eq:period-claim} holds.

Assume from now on that $t\ge2$. Fix arbitrary $n\ge1$ and decompose it as $n=2^h w$ with $w$ odd, as in~\eqref{eq:n-2-decomp}. The three ranges $h=0$, $1\le h<t$, and $h\ge t$ exhaust all possibilities, and each is treated separately.

\medskip\noindent\textit{Case 1: $h=0$.} The integer $n$ is odd. Since $b$ is even, $n+b$ is also odd. Therefore neither $n^n$ nor $(n+b)^{n+b}$ is divisible by $b$, and
\[
 U_b(n^n)=n^n,\qquad U_b((n+b)^{n+b})=(n+b)^{n+b}.
\]
The congruence $n+b\equiv n\pmod b$ implies
\begin{align*}
 (n+b)^{n+b}
 &\equiv n^{n+b}\pmod b
 &&\text{by substituting congruent bases}\\
 &=n^n n^b
 &&\text{by the exponent law}\\
 &\equiv n^n\cdot1\pmod b
 &&\text{since }n^b\equiv1\pmod b\text{ by~\eqref{eq:oddunit-b}}\\
 &\equiv n^n\pmod b.
\end{align*}
Because both normalized integers are congruent modulo $b$, their digits are equal. Thus~\eqref{eq:period-claim} holds when $h=0$.

\medskip\noindent\textit{Case 2: $1\le h<t$.} Here
\begin{align}
 n+b
 &=2^h w+2^t\notag\\
 &=2^h\bigl(w+2^{t-h}\bigr).\label{eq:nplusb}
\end{align}
Define $w'=w+2^{t-h}$. Since $t-h\ge1$, the term $2^{t-h}$ is even and $w$ is odd; hence $w'$ is odd. Equation~\eqref{eq:nplusb} shows that
\begin{equation}\label{eq:equal-h}
 v_2(n+b)=h=v_2(n).
\end{equation}
The normalized exponent remainder in Lemma~\ref{lem:normal-2} for $n$ is $r_n=\remd{t}{hn}$; for $n+b$ it is $r_{n+b}=\remd{t}{h(n+b)}$, since the valuation is again $h$. Their arguments differ by
\begin{equation}\label{eq:remainder-diff}
 h(n+b)-hn=hb.
\end{equation}
By Lemma~\ref{lem:t-divides-b}, $t\mid b$, and therefore $t\mid hb$. The two arguments of the remainders are congruent modulo $t$, so their unique least nonnegative remainders coincide:
\begin{equation}\label{eq:same-r}
 r_{n+b}=r_n=:r.
\end{equation}
Lemma~\ref{lem:normal-2} and~\eqref{eq:same-r} now give the exact integer formulas
\begin{equation}\label{eq:two-U-period}
 U_b(n^n)=2^r w^n,\qquad
 U_b((n+b)^{n+b})=2^r(w')^{n+b}.
\end{equation}
It remains to prove $(w')^{n+b}\equiv w^n\pmod{2^t}$.

Since $w'$ is odd, Lemma~\ref{lem:odd-unit2} gives $(w')^b\equiv1\pmod{2^t}$. Thus
\begin{align}
 (w')^{n+b}
 &=(w')^n(w')^b\notag\\
 &\equiv(w')^n\pmod{2^t}.\label{eq:remove-b-exponent}
\end{align}
To compare $(w')^n$ with $w^n$, put $e=t-h$, so $e\ge1$ and
\begin{equation}\label{eq:w-diff}
 w'-w=2^e.
\end{equation}

\smallskip\noindent\textit{Subcase 2(a): $e\ge2$.}
The integers $w',w$ are odd and~\eqref{eq:w-diff} gives $2^e\mid(w'-w)$. Apply Lemma~\ref{lem:lift} with $A=w'$, $B=w$, the current exponent $h$, and the additional positive integer $w$ from $n=2^h w$. This yields
\begin{align*}
 (w')^n
 &=(w')^{2^h w} &&\text{because }n=2^h w\\
 &\equiv w^{2^h w}\pmod{2^{e+h}}
 &&\text{by~\eqref{eq:lift-w}}\\
 &=w^n &&\text{because }n=2^h w.
\end{align*}
The modulus is $2^{e+h}=2^{t-h+h}=2^t=b$, so
\begin{equation}\label{eq:wcompare1}
 (w')^n\equiv w^n\pmod b.
\end{equation}

\smallskip\noindent\textit{Subcase 2(b): $e=1$.}
Now $t-h=1$, hence $h=t-1$ and $n=2^{t-1}w$. In particular $2^{t-1}\mid n$. Both $w'$ and $w$ are odd; Lemma~\ref{lem:odd-unit2} applied separately to each gives
\[
 (w')^{2^{t-1}}\equiv1\pmod{2^t},\qquad
 w^{2^{t-1}}\equiv1\pmod{2^t}.
\]
Raise both congruences to the exponent $w$ (because $n=2^{t-1}w$):
\begin{equation}\label{eq:wcompare2}
 (w')^n\equiv1\equiv w^n\pmod{2^t}.
\end{equation}

Both subcases prove $(w')^n\equiv w^n\pmod{2^t}$. Substituting this into~\eqref{eq:remove-b-exponent} yields
\begin{equation}\label{eq:combined-odd}
 (w')^{n+b}\equiv(w')^n\equiv w^n\pmod{2^t}.
\end{equation}
Multiply~\eqref{eq:combined-odd} by the common factor $2^r$ and apply~\eqref{eq:two-U-period}:
\[
 U_b((n+b)^{n+b})\equiv2^r(w')^{n+b}
 \equiv2^rw^n=U_b(n^n)\pmod b.
\]
Their unique last nonzero digits are therefore equal. This proves~\eqref{eq:period-claim} in the whole range $1\le h<t$.

\medskip\noindent\textit{Case 3: $h\ge t$.}
Because $n=2^h w$ and $h\ge t$, the integer $b=2^t$ divides $n$. It also divides $n+b$. It is therefore enough to verify that
\begin{equation}\label{eq:multiple-one}
 b\mid z\quad\Longrightarrow\quad\mathfrak S_b(z)=1
\end{equation}
for any positive $z$. Let $z=2^v u$ with $u$ odd. Since $b\mid z$, one has $v\ge t$. Lemma~\ref{lem:t-divides-b} gives $t\mid b$, hence $t\mid z$. It follows that
\[
 t\mid vz,\qquad \remd{t}{vz}=0.
\]
By Lemma~\ref{lem:normal-2},
\begin{equation}\label{eq:z-normalized}
 U_b(z^z)=2^{\remd{t}{vz}}u^z=u^z.
\end{equation}
Also $2^{t-1}\mid b\mid z$ by Lemma~\ref{lem:t-divides-b}; hence $z$ is a multiple of $2^{t-1}$. The odd-unit congruence~\eqref{eq:oddunit} gives
\[
 u^z\equiv1\pmod{2^t}.
\]
Combining this with~\eqref{eq:z-normalized} gives $U_b(z^z)\equiv1\pmod b$ and thus $\mathfrak S_b(z)=1$. This proves~\eqref{eq:multiple-one}. Apply it to both $z=n$ and $z=n+b$ to obtain
\[
 \mathfrak S_b(n+b)=1=\mathfrak S_b(n).
\]
The three cases are exhaustive, so~\eqref{eq:period-claim} holds for every $n\ge1$.
\end{proof}

\section{Assembly of the classification}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $b\ge2$. By the fundamental theorem of arithmetic it has exactly one of the forms in~\eqref{eq:partition}.

If $b$ has at least two distinct prime divisors, Theorem~\ref{thm:mixed} establishes~\eqref{eq:logicaltarget}. Hence the sequence is not eventually periodic.

If $b=p^a$ for an odd prime $p$, Theorem~\ref{thm:odd-nonperiod} establishes~\eqref{eq:logicaltarget}. Hence the sequence is not eventually periodic.

If $b=2^a$ and $a$ is not a power of two, Theorem~\ref{thm:2a-negative} establishes~\eqref{eq:logicaltarget}. Hence the sequence is not eventually periodic.

The only remaining possibility is $b=2^a$ with $a=2^s$ for some integer $s\ge0$. In that case $b=2^{2^s}$, and Theorem~\ref{thm:periodic} proves the stronger equality
\[
 \mathfrak S_b(n+b)=\mathfrak S_b(n)\quad\text{for every }n\ge1.
\]
This is periodicity from the first term with period $b$. No other base has an eventual period by the preceding three cases. The equivalence~\eqref{eq:target} and the additional assertion~\eqref{eq:positive-target} follow.
\end{proof}

\section{Detailed symbolic examples}
The examples below supply arithmetic checks of each type of construction. Their role is explanatory: the results of the preceding sections cover arbitrary integers and do not depend on these particular values.

\begin{example}[Mixed-prime base with $c=0$: $b=12$, $T=5$]\label{ex:12}
The complete prime factorization is
\[
 b=12=2^2\cdot3^1,\qquad v_2(T)=v_2(5)=0,\quad v_3(T)=v_3(5)=0.
\]
The two ratios are $0/2=0$ and $0/1=0$. Select $p=2$, $a=2$, $c=0$; either minimizing prime is admissible. Then
\[
 g=\gcd(2,0)=2,\quad d=2/2=1,\quad
 d_{\mathrm{in}}=d_{\mathrm{out}}=1.
\]
Choose $q=3$. Then $M=q\,d_{\mathrm{out}}=3$. The Bézout congruence $2h\equiv1\pmod3$ has the positive solution $h=2$, hence
\[
 m=ph=2\cdot2=4.
\]
Check each requirement separately:
\[
 2\mid4,\qquad3\nmid4,\qquad d_{\mathrm{out}}=1\mid(4-1)=3.
\]
With $N\le12$, the choice $k=1$ is admissible: $b^k=12\ge N$, $ka_2=2>0=v_2(T)$, $ka_3=1>0=v_3(T)$, and $1\mid12$. Therefore
\[
 n_0=12,\quad n_1=12\cdot4=48,\qquad
 y_0=12+5=17,\quad y_1=48+5=53.
\]
At the original indices,
\begin{align*}
 U_{12}(12^{12})&=12^{12}/12^{12}=1,\\
 U_{12}(48^{48})&=(12\cdot4)^{48}/12^{48}=4^{48}.
\end{align*}
The first digit is $\mathfrak S_{12}(12)=1$. Since $4^2=16\equiv4\pmod{12}$, induction gives $4^n\equiv4\pmod{12}$ for every $n\ge1$, and therefore $\mathfrak S_{12}(48)=4$, which is divisible by $p=2$.

Since $v_2(17)=v_2(53)=0$, no factor $12$ is removed from either shifted power. Their residues are
\[
 17\equiv5\pmod{12},\quad 53\equiv5\pmod{12},\quad
 5^2\equiv1\pmod{12}.
\]
Both exponents $17$ and $53$ are odd, so
\[
 \mathfrak S_{12}(17)=5^{17}\bmod12=5,
 \qquad \mathfrak S_{12}(53)=5^{53}\bmod12=5.
\]
The two shifted digits are odd, while the original digits are $1$ and $4$. In particular the shift by $T=5$ fails at the second index: $\mathfrak S_{12}(53)=5\ne4=\mathfrak S_{12}(48)$.
\end{example}

\begin{example}[An external difference modulus: $b=96$, $T=6$]\label{ex:96}
Factor
\[
 96=2^5\cdot3,
 \qquad T=6=2\cdot3.
\]
The ratios are
\[
 \rho_2=\frac{v_2(6)}5=\frac15,
 \qquad \rho_3=\frac{v_3(6)}1=1.
\]
Their minimum is $1/5$, so $p=2$, $a=5$, $c=1$. Consequently
\[
 g=\gcd(5,1)=1,\quad d=5,\quad
 d_{\mathrm{in}}=1,\quad d_{\mathrm{out}}=5.
\]
Choose $q=3$ and compute $M=q\,d_{\mathrm{out}}=15$. Since $2\cdot8=16\equiv1\pmod{15}$, let $h=8$ and $m=2\cdot8=16$. Then
\[
 2\mid16,\qquad16\equiv1\pmod3,\qquad16\equiv1\pmod5.
\]
Take $k=2$, for which
\[
 5k=10>v_2(6)=1,\qquad k=2>v_3(6)=1.
\]
The two original indices are
\begin{align*}
 n_0&=96^2=9216,\\
 n_1&=96^2\cdot16=147456.
\end{align*}
Their difference is $n_1-n_0=9216\cdot15$, which is divisible by $d=5$. The shifted indices are
\[
 y_0=9222,\qquad y_1=147462.
\]
By the high-valuation-shift lemma,
\[
 v_2(y_0)=v_2(y_1)=v_2(6)=1,
 \qquad v_3(y_0)=v_3(y_1)=v_3(6)=1.
\]
The selected-prime residual is
\begin{align*}
 r_0&=1\cdot9222-5\left\lfloor\frac{9222}{5}\right\rfloor
 =9222-5\cdot1844=2,\\
 r_1&=1\cdot147462-5\left\lfloor\frac{147462}{5}\right\rfloor
 =147462-5\cdot29492=2.
\end{align*}
Thus both shifted normalized powers have $2$-adic valuation exactly $2$. Their last nonzero digits are both even. Originally $\mathfrak S_{96}(n_0)=1$ is odd and $\mathfrak S_{96}(n_1)$ is even because $2\mid m=16$. Hence at least one of the two indices contradicts a proposed period $T=6$.
\end{example}

\begin{example}[Odd prime power: $b=9$, $T=1$]\label{ex:9}
Here $p=3$, $a=2$, $T=1$, $c=v_3(1)=0$, and
\[
 d=\frac2{\gcd(2,0)}=1,\quad
 d_{\mathrm{in}}=d_{\mathrm{out}}=1,\quad M=\operatorname{lcm}(2,1)=2.
\]
Choose $h=2$, for which $Mh=4\equiv1\pmod3$, and set $m=1+Mh=5$. Then
\[
 m\equiv2\pmod3,\quad m\equiv1\pmod2,\quad3\nmid m.
\]
Set $k=1$: $ak=2\ge c+a=2$, and all other conditions hold for $N\le9$. The two unshifted indices are $n_0=3^2=9$ and $n_1=9\cdot5=45$, and their shifts are $10$ and $46$.

At the original indices,
\[
 U_9(9^9)=1,\qquad U_9(45^{45})=5^{45}.
\]
Because $5^2\equiv7\pmod9$ and $5^3\equiv8\pmod9$, while $5^6\equiv1\pmod9$, the exponent $45=6\cdot7+3$ gives
\[
 \mathfrak S_9(9)=1,\qquad
 \mathfrak S_9(45)\equiv5^{45}\equiv5^3\equiv8\pmod9.
\]
At the shifted indices, no complete factor of $9$ divides either $10^{10}$ or $46^{46}$, since $10$ and $46$ are both coprime to $3$. As
\[
 10\equiv1\pmod9,\qquad46\equiv1\pmod9,
\]
it follows directly that
\[
 \mathfrak S_9(10)=1=\mathfrak S_9(46).
\]
Thus the proposed period $T=1$ fails at $n_1=45$: $1\ne8$.
\end{example}

\begin{example}[Power-of-two base with a non-power-of-two exponent: $b=8$, $T=1$]\label{ex:8}
The exponent of the base is $a=3$, which has the odd prime divisor $\ell=3$. With $c=v_2(1)=0$,
\[
 d=3/\gcd(3,0)=1,\qquad D=1,\qquad j=\varphi(1)=1.
\]
Choose $k=1$; then $n_0=2^{3}=8$ and $n_1=2^{3+1}=16$. Their difference is $8$, divisible by $d=1$. At the first index,
\[
 U_8(8^8)=1.
\]
At the second index,
\begin{align*}
 16^{16}&=2^{64},\\
 \nu_8(16^{16})&=\left\lfloor\frac{64}{3}\right\rfloor=21,\\
 U_8(16^{16})&=\frac{2^{64}}{(2^3)^{21}}=2^{64-63}=2.
\end{align*}
Hence $\mathfrak S_8(8)=1$ and $\mathfrak S_8(16)=2$. After shifting by $T=1$, the indices become $9$ and $17$. Both are odd, so no factors of $8$ are removed, and
\[
 9^9\equiv1^9\equiv1\pmod8,
 \qquad17^{17}\equiv1^{17}\equiv1\pmod8.
\]
Thus $\mathfrak S_8(9)=\mathfrak S_8(17)=1$, contradicting simultaneous invariance at both original indices.
\end{example}

\begin{example}[An exceptional base: $b=16$, $n=6$]\label{ex:16}
Here $s=2$, $t=2^2=4$, and $b=2^4=16$. For $n=6=2\cdot3$, we have $h=1$ and $w=3$, so
\[
 r_n=hn-4\left\lfloor\frac{hn}{4}\right\rfloor
 =6-4\cdot1=2.
\]
By Lemma~\ref{lem:normal-2}, $U_{16}(6^6)=2^2\cdot3^6$. Since $3^2=9$ and $3^4=81\equiv1\pmod{16}$,
\[
 U_{16}(6^6)\equiv4\cdot3^6\equiv4\cdot9=36\equiv4\pmod{16}.
\]
Now $n+b=22=2\cdot11$, again with $h=1$ and $w'=11$. Its remainder is
\[
 r_{22}=22-4\left\lfloor\frac{22}{4}\right\rfloor
 =22-4\cdot5=2=r_6.
\]
Therefore $U_{16}(22^{22})=4\cdot11^{22}$. Compute
\[
 11^2=121\equiv9\pmod{16},\qquad11^4\equiv9^2=81\equiv1\pmod{16}.
\]
Because $22=4\cdot5+2$,
\[
 11^{22}\equiv(11^4)^5\cdot11^2\equiv1^5\cdot9=9\pmod{16}.
\]
Hence
\[
 \mathfrak S_{16}(22)\equiv4\cdot9=36\equiv4\pmod{16}
 =\mathfrak S_{16}(6).
\]
This explicit instance agrees with Theorem~\ref{thm:periodic}, whose proof covers every $n$.
\end{example}

\section{Boundary conditions and quantified dependency audit}
\begin{proposition}[No exceptional parameter is omitted]\label{prop:boundary}
The constructions in Theorems~\ref{thm:mixed}, \ref{thm:odd-nonperiod}, and \ref{thm:2a-negative} remain valid under all of the following possibilities: $c=0$; $d=1$; an internal or external component of $d$ equal to $1$; repeated prime powers in the base; more than one minimizing ratio in~\eqref{eq:pchoice}; and arbitrarily large $T,N$.
\end{proposition}
\begin{proof}
When $c=0$, the gcd in~\eqref{eq:gd} is $g=\gcd(a,0)=a$, so $d=a/a=1$. The remainder $\remd{a}{cy}$ becomes $\remd{a}{0}=0$, as required by the shifted-state formula. The difference condition $d\mid(y_1-y_0)$ is then automatically true. When $d=1$ for any other reason, the same divisibility conclusion applies.

When $d_{\mathrm{out}}=1$, the congruence $x\equiv1\pmod{d_{\mathrm{out}}}$ has no content; the mixed-prime construction still has modulus $M=q\ge2$, and the odd-prime construction still has modulus $M\ge p-1\ge2$. When $d_{\mathrm{in}}=1$, its divisibility into any positive integer is automatic. In the even-base case $D=1$, the definition $\varphi(1)=1$ gives $j=1$, and the congruence $2^j\equiv1\pmod D$ is automatic.

Repeated prime factors of $b$ are encoded by the arbitrary exponents $a_i\ge1$ in~\eqref{eq:b-factor}; no lemma assumes $a_i=1$. When more than one $\rho_i$ is minimal, selecting any minimizing index still yields~\eqref{eq:all-floor-lines}, since the minimum itself is unchanged. For arbitrary $T$ all $v_{p_i}(T)$ are finite, and for arbitrary $N$ powers $b^k$ tend to infinity. Hence the finite systems of lower bounds on $k$ in Lemmas~\ref{lem:k-mixed}, \ref{lem:oddindices}, and~\ref{lem:2a-indices} always have a simultaneous solution. No maximum bound on $T$ or $N$ occurs in any proof.
\end{proof}

The quantifier order for all three negative branches is the same:
\begin{equation}\label{eq:final-quantifiers}
\begin{gathered}
\forall b\in\mathcal B\quad\forall T\ge1\quad\forall N\ge1\\
\exists n_0,n_1\ge N:\quad
 \neg\left[
 \begin{array}{l}
 \mathfrak S_b(n_0+T)=\mathfrak S_b(n_0)\ \text{and}\\
 \mathfrak S_b(n_1+T)=\mathfrak S_b(n_1)
 \end{array}\right].
\end{gathered}
\end{equation}
where $\mathcal B$ is the corresponding class of bases. Choosing the endpoint at which equality fails gives precisely~\eqref{eq:logicaltarget}. It is important that $m$ and $k$ are permitted to depend on $b,T,N$: the definition of a period requires the equality at every sufficiently large $n$, so one legal index chosen after $T,N$ suffices to contradict it.

\begin{remark}[Comparison of the two proof mechanisms]
The mixed-prime and nonexceptional even-prime-power arguments distinguish unshifted digits by divisibility by a selected prime and force agreement of that divisibility after a common shift. The odd-prime-power argument distinguishes unshifted digits modulo the prime and establishes equality of the complete shifted digits modulo the full base. The periodic exceptional branch uses neither contradiction mechanism: it proves a direct period by comparing normalized odd factors and their exponent remainders. These are separate exact operations; none follows from a finite range of numerical examples.
\end{remark}

\medskip
\noindent\textbf{Author contact information.}\\
\textit{E-mail:} \href{mailto:chealuke91@gmail.com}{\texttt{chealuke91@gmail.com}}\\
\textit{ORCID:} \href{https://orcid.org/0009-0001-5957-0898}{0009-0001-5957-0898}

\end{document}